\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\newcommand{\A}{\mathbb{A}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Sph}{\mathbb{S}}

\title[\'Etale surjections onto Danielewski surfaces]{\'Etale surjections from the affine plane onto
Danielewski surfaces}
\author{Ryosuke Adachi}
\date{December 20, 2026}

\begin{document}

\begin{abstract}
We construct \'etale morphisms from the affine plane onto the Danielewski surfaces $x^my=f(z)$,
where $m\ge2$ and $f$ is a polynomial of degree $d\ge2$ with simple roots, over an algebraically
closed field of characteristic zero. In their work on the Jacobian conjecture, Borisov, Gabber and
Vasiu raised the question whether the surfaces $x^my=z(z-1)$ with $m\ge1$ admit an \'etale morphism from the
plane whose image has a finite complement. We show that for all $m\ge2$ the
complement can even be empty. The proof first constructs
an \'etale morphism that omits exactly $d-1$ points. Composing it with an automorphism that moves
these points and with a second \'etale morphism gives a surjection. We also consider \'etale
morphisms that are equivariant for the actions of the multiplicative group with weights $(1,-m)$ on the
plane and $(1,-m,0)$ on the surface. Every equivariant \'etale morphism omits at least $d-1$ points, and
its geometric degree is at least $1+\max(2,d-1)(m-1)$ if its image has a finite complement. Both bounds
are attained.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A \emph{Keller map} of the plane is a polynomial map $\C^2\to\C^2$ whose Jacobian determinant is a
non-zero constant, that is, an \'etale endomorphism of the complex affine plane $\A^2$. The plane Jacobian
conjecture asserts that every Keller map of the plane is an automorphism \cite{BCW}. Miyanishi
considered Keller maps that factor into two \'etale morphisms $\A^2\to X\to\A^2$, where $X$ is a smooth
affine surface \cite[\S1]{MiyanishiOWR}. Miyanishi
restricted attention to factorizations in which each of the two morphisms omits at most finitely many
points \cite[Introduction]{Miyanishi2005}. An \'etale
morphism with this property from a smooth affine surface to $X$ is called an \emph{affine
pseudo-covering} of $X$ \cite[\S1]{Miyanishi2005}. Miyanishi therefore asked which surfaces have an
affine pseudo-covering by the affine plane, and constructed examples for several classes of surfaces
with an $\A^1$-fibration \cite{Miyanishi2005}.

We study this question for Danielewski surfaces. Throughout, $k$ is an algebraically closed field of
characteristic zero, and $m\ge1$ is an integer. For a polynomial $f\in k[z]$ of degree $d\ge2$ with
simple roots, the \emph{Danielewski surface} $D_f$ is
\[
  D_f=\{(x,y,z)\in\A^3 : x^my=f(z)\}.
\]
These smooth surfaces and their generalizations are well studied, in particular because of Danielewski's
counterexample to the cancellation problem \cite[Introduction]{DuboulozPoloni}. We assume $m\ge2$ unless
stated otherwise.

For $f(z)=z(z-1)$, the question appears in recent work of Borisov, Gabber and Vasiu on \'etale
endomorphisms of affine spaces \cite{BGV}. They write that they do not know whether there are \'etale
morphisms from the plane to the surfaces $x^my=z(z-1)$ with $m\ge1$ whose image has a finite
complement \cite[Remark~25.5]{BGV}. For $m\ge2$, we construct surjective \'etale morphisms from the
plane to these surfaces, and more generally to $D_f$ for every polynomial $f$ with simple roots. We also show that a surjective \'etale
morphism $\A^2\to D_f$ is never equivariant for the actions \eqref{eq:actions} of the
multiplicative group.

\subsection{Results}\label{subsec:results}

Our first theorem gives \'etale morphisms from the plane to every surface $D_f$, first with a finite
complement and then surjective. It also gives their \emph{geometric degrees}, that is, the degrees of the
corresponding extensions of function fields.

\begin{theorem}\label{thm:main}
Let $m\ge2$, let $f\in k[z]$ be a polynomial of degree $d\ge2$ with simple roots, and put
\begin{equation}\label{eq:N}
  N=1+r(m-1),\qquad\text{where }r=\max(2,d-1).
\end{equation}
\begin{enumerate}
\item\label{main:finite} There is an \'etale morphism $\A^2\to D_f$ of geometric degree $N$ whose image omits
exactly $d-1$ points.
\item\label{main:onto} For every integer $n\ge2$, there is a surjective \'etale morphism $\A^2\to D_f$
of geometric degree $N^n$.
\end{enumerate}
\end{theorem}

The number $N$ is the degree of a polynomial $B$ in one variable from which we construct the morphisms,
and $r$ is the number of critical points of $B$. We explain the choice of $r$ in \cref{sec:morphism}.

For $f(z)=z(z-1)$, one has $d=2$ and $N=2m-1$. This gives the following answer to the question of
Borisov, Gabber and Vasiu for $m\ge2$.

\begin{corollary}\label{cor:bgv}
For every integer $m\ge2$, there are an \'etale morphism of geometric degree $2m-1$ from $\A^2$ to the surface
$x^my=z(z-1)$ whose image omits exactly one point, and a surjective \'etale morphism of geometric degree
$(2m-1)^2$ from $\A^2$ to this surface.
\end{corollary}

Our second theorem explains the numbers $d-1$ and $N$ in \cref{thm:main}~\ref{main:finite}. The
multiplicative group acts on the plane with weights $(1,-m)$ and on $D_f$ with weights $(1,-m,0)$, that is, by
\begin{equation}\label{eq:actions}
  \lambda\cdot(u,v)=(\lambda u,\lambda^{-m}v)\ \text{ on }\A^2,\qquad
  \lambda\cdot(x,y,z)=(\lambda x,\lambda^{-m}y,z)\ \text{ on }D_f,
\end{equation}
and the morphism that we construct for \cref{thm:main}~\ref{main:finite} is equivariant for these
actions. Among all equivariant \'etale morphisms $\A^2\to D_f$ whose image has a finite complement, it
has the least number of omitted points and the least geometric degree.

\begin{theorem}\label{thm:equivariant}
Let $m$, $f$, $d$ and $N$ be as in \cref{thm:main}, and let $\varphi\colon\A^2\to D_f$ be an \'etale
morphism that is equivariant for the actions \eqref{eq:actions}. The image of $\varphi$ omits at
least $d-1$ points. If it omits only finitely many points, then the geometric degree of $\varphi$ is at least $N$. Both bounds are attained:
there is an equivariant \'etale morphism $\A^2\to D_f$ of geometric degree $N$ whose image omits exactly $d-1$ points.
\end{theorem}

Since $d\ge2$, a surjective \'etale morphism $\A^2\to D_f$ is never equivariant for these actions. The
proof of \cref{thm:main}~\ref{main:onto} therefore uses an automorphism that is not equivariant.

\subsection{Method of proof}\label{subsec:method}

The case $m=d=2$ of \cref{thm:main} can be written down in full and shows how the proof works.

\begin{example}\label{ex:cubic}
Let $D$ be the surface $x^2y=z^2-1$, that is, $D=D_f$ for $m=2$ and $f(z)=z^2-1$. Consider the
morphisms
\begin{align*}
  \iota\colon\A^2&\to D, & \iota(u,v)&=\bigl(u,\ v(2+u^2v),\ 1+u^2v\bigr),\\
  \eta\colon D&\to D, & \eta(x,y,z)&=\bigl(x(4z^2-1),\ y,\ 4z^3-3z\bigr),\\
  \tau\colon D&\to D, & \tau(x,y,z)&=\bigl(x,\ y+2z+x^2,\ z+x^2\bigr).
\end{align*}
The morphism $\iota$ is an isomorphism from the plane onto the complement of the line $x=0$, $z=-1$ in
$D$ (\cref{lem:chart}). Dubouloz and Palka give the morphism $\eta$ in terms of Chebyshev polynomials
\cite[Example~4.3]{DuboulozPalka}. It is a surjective \'etale endomorphism of geometric degree $3$
(\cref{ex:two}). The morphism $\tau$ is an automorphism with the inverse
$(x,y,z)\mapsto(x,\ y-2z+x^2,\ z-x^2)$, and it moves the points of the line $x=0$, $z=-1$.

Let $p=(0,0,-1)$ and $q=\tau(p)=(0,-2,-1)$. The image of $\eta\circ\iota$ is $D\setminus\{p\}$, as we show
in \cref{ex:two}, so the image of $\tau\circ\eta\circ\iota$ is $D\setminus\{q\}$ (\cref{fig:cubic}). The
morphism $\eta$ maps $D\setminus\{q\}$ onto $D$, because $\eta$ is surjective and the point $\eta(q)=q$ has
two further preimages $(x,-2,\frac12)$ with $x^2=\frac38$.
Hence the composition
\[
  \eta\circ\tau\circ\eta\circ\iota\colon\A^2\to D
\]
is surjective. It is \'etale of geometric degree $9$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.575cm,y=0.62cm,>={Stealth[length=4pt]},font=\footnotesize,
  omit/.style={circle,draw,fill=white,inner sep=1.5pt},pt/.style={circle,fill,inner sep=1.4pt}]
\newcommand{\panel}[3]{%
  \fill[black!6] (#1-1.75,-3) rectangle (#1+1.75,1.5);
  \draw[thick] (#1+1,-3)--(#1+1,1.5);
  \node[above] at (#1+1,1.5) {$z=1$};
  \node[above] at (#1-1,1.5) {$z=-1$};
  \node[below] at (#1,-3.1) {#2};
  \node[below] at (#1,-4.0) {geometric degree $#3$};}
\panel{0}{$\iota(\A^2)$}{1}
\draw[thick,densely dashed] (-1,-3)--(-1,1.5);
\panel{6}{$(\eta\circ\iota)(\A^2)$}{3}
\draw[thick] (5,-3)--(5,1.5);
\node[omit,label={[label distance=-1pt]right:$p$}] at (5,0) {};
\panel{12}{$(\tau\circ\eta\circ\iota)(\A^2)$}{3}
\draw[thick] (11,-3)--(11,1.5);
\node[omit,label={[label distance=-1pt]left:$q$}] at (11,-2) {};
\node[pt] (s) at (12.5,-2) {};
\panel{18}{$(\eta\circ\tau\circ\eta\circ\iota)(\A^2)=D$}{9}
\draw[thick] (17,-3)--(17,1.5);
\node[pt,label={[label distance=-1pt]right:$q$}] (t) at (17,-2) {};
\node (A) at (-4.1,0.7) {$\A^2$};
\draw[->] (A)--node[above]{$\iota$}(-2.1,0.7);
\foreach \a/\l in {2.1/\eta,8.1/\tau,14.1/\eta} \draw[->] (\a,0.7)--node[above]{$\l$}(\a+1.8,0.7);
\draw[->,shorten >=1pt,shorten <=1pt] (s) to[bend left=14] (t);
\end{tikzpicture}
\caption{The images of the plane in \cref{ex:cubic}, drawn in the coordinates $z$ (horizontal) and $y$
(vertical), and the geometric degrees of the morphisms from the plane. The vertical lines are the two
lines of $D$ with $x=0$. The dashed line and the white points are omitted. The black point in the third
picture stands for the two points other than $q$ that $\eta$ maps to $q$.}
\label{fig:cubic}
\end{figure}

For general $f$, the role of $\eta$ is played by an \'etale morphism
\[
  \pi\colon D_g\to D_f,\qquad \pi(x,y,z)=\bigl(x\,A(z),\ y\,C(z),\ B(z)\bigr),
\]
where $g$ is another polynomial of degree $d$ with simple roots, and $A$, $B$ and $C$ are polynomials in
one variable. The morphism $\pi$ is \'etale because we choose $A$ and $B$ with $dB/dz=A^{m-1}$. Let
$b_1,\dots,b_d$ be the roots of $f$. We also choose $B$ such that $b_2,\dots,b_d$ are critical values of
$B$. The restriction of $\pi$ to a suitable open affine plane in $D_g$ omits exactly the points $(0,0,b_i)$
with $i\ge2$. The critical points of $B$ provide preimages with $x\ne0$ for all other points of the lines
$x=0$, $z=b_i$ with $i\ge2$. As in the example, we can
therefore move the omitted points by an automorphism and compose two morphisms of this form to obtain a
surjective morphism.

For \cref{thm:equivariant}, we show that every equivariant \'etale morphism $\A^2\to D_f$ is also given by
three polynomials in one variable. As in the equation $dB/dz=A^{m-1}$, the derivative of one of them is a
constant multiple of the $(m-1)$-st power of another. The bounds follow from a comparison of the
multiplicities of the roots.

\subsection{Relation to earlier work}\label{subsec:earlier}

The new points in this paper are the passage from a finite complement to a surjection, the case of
an arbitrary polynomial $f$ with simple roots, and the lower bounds in \cref{thm:equivariant}.

\emph{Surjections from affine spaces.} Arzhantsev proves that every variety covered by open subsets
isomorphic to affine spaces is the image of an affine space \cite[Theorem~B]{Arzhantsev}. For a smooth
variety $X$ of this kind over $\C$, Kusakabe proves that $\A^{\dim X+1}$ suffices
\cite[Theorem~1.2 and Example~2.4]{Kusakabe}. It is an open question whether every variety $X$ that is the image of
an affine space is also the image of $\A^{\dim X}$ \cite[\S1]{BalchBarth}. The surfaces $D_f$ are covered by open
affine planes, by \cite[Remark~3]{Arzhantsev} for the projection to the coordinate $x$. \Cref{thm:main}~\ref{main:onto}
shows that $D_f$ is the image of $\A^2$, and that the surjection can be chosen \'etale.

\emph{Endomorphisms of Danielewski surfaces.} Dubouloz and Palka construct \'etale endomorphisms of $D_f$ for
$k=\C$ and $f(z)=z^d-1$ \cite[Theorem~D]{DuboulozPalka}. For $d=2$, every surface
$D_f$ is isomorphic to the surface $x^my=z^2-1$, by an affine change of the coordinate $z$ and a scaling of $y$.
The restriction of one of these endomorphisms to an open
affine plane omits exactly $d-1$ points (\cref{rem:dp}). Its geometric degree $1+d(m-1)$ equals $N$ for $d=2$ and is larger than $N$ for
$d\ge3$.

\emph{Notes of Cassidy.} Two notes of August 2026 in a public research repository of Cassidy also concern $k=\C$.
The first note constructs, for every
$m\ge2$, an \'etale morphism of geometric degree $m(m-1)+1$ from $\A^2$ to a surface $x^my=z(z-\beta)$ with
$\beta\ne0$ whose image omits exactly one point \cite[THM-3576]{Cassidy}. For $m\ge3$, this geometric degree is larger
than $N=2m-1$. The second note extends the
construction to surfaces $D_f$ with $d\ge3$, where $f$ is not prescribed but results from the construction
\cite[THM-3581]{Cassidy}. The notes do not consider surjective morphisms onto $D_f$. Both the
endomorphisms of Dubouloz and Palka and Cassidy's first note give a positive answer to the question of Borisov,
Gabber and Vasiu for $m\ge2$ and $k=\C$.

\emph{Affine pseudo-coverings.} Miyanishi constructs affine pseudo-coverings $\A^2\to X$ for several
classes of complex surfaces $X$ \cite[Lemmas~1.9, 1.10 and~1.13]{Miyanishi2005}. Some of them are surjective. Whenever
one of them is not an isomorphism, the surface $X$ has a non-trivial fundamental group
\cite[Lemma~1.4 and Definition~1.5]{Miyanishi2005}. The surfaces $D_f$ are simply connected for $k=\C$, as we show in the proof of
\cref{prop:galois}, so they are not among these surfaces $X$. Miyanishi also asked whether a smooth affine
variety with a finite fundamental group has affine pseudo-coverings by the affine space of arbitrarily high
geometric degree \cite[Remark~1.11\,(3)]{Miyanishi2005}. By \cref{thm:main}~\ref{main:onto}, the answer is
positive for the surfaces $D_f$.

\emph{The Jacobian conjecture.} Our theorems concern the first morphism in the factorizations $\A^2\to X\to\A^2$ that Miyanishi
considered. For $k=\C$, an \'etale morphism $D_f\to\A^2$, composed with a morphism of \cref{thm:main},
would be a Keller map of geometric degree greater than one and hence a counterexample to the plane
Jacobian conjecture. We do not construct \'etale morphisms $D_f\to\A^2$, and \cref{thm:main} does not
decide the conjecture in either direction.
For $m=1$, there are no \'etale morphisms $D_f\to\A^2$ (\cref{prop:noplane}).

\emph{The family of Borisov, Gabber and Vasiu.} The surfaces $x^my=z(z-1)$ belong to a larger family of surfaces that Borisov, Gabber and Vasiu
index by pairs of polynomials in a variable $t$. In \cite[Remark~25.5]{BGV}, the question is
stated for the surface $\Sph^2_{t-1,t^\ell,K}$ with $\ell\ge0$, which is given by the equation
$x(x-1)+y^{\ell+1}z=0$ over an algebraically closed field $K$ of characteristic zero. The isomorphism $(x,y,z)\mapsto(y,-z,x)$ maps it to the surface $x^my=z(z-1)$ with
$m=\ell+1$. They also note that an \'etale morphism as in their question cannot be generically Galois, by
\cite[Lemma~1.9\,(2)]{Miyanishi2005}. \Cref{prop:galois} extends this to all polynomials $f$. In positive
characteristic, they construct surjective \'etale morphisms from the plane onto the surface $xy=z(z-1)$ and
onto certain open subsets of the other surfaces in this family \cite[\S25]{BGV}. Our theorems even
hold in characteristic $p>N$ (\cref{rem:charp}). In this case,
\cref{thm:main}~\ref{main:onto} gives surjective \'etale morphisms from the plane onto the whole surfaces $D_f$.

\subsection{Organization}

\Cref{sec:polynomials} constructs the polynomial $B$, and \cref{sec:morphism} the morphism $\pi$.
\Cref{sec:proof} proves \cref{thm:main}, and \cref{sec:equivariant} proves \cref{thm:equivariant}.
\Cref{sec:questions} shows that there is no \'etale morphism $D_f\to\A^2$ for $m=1$, discusses the least
geometric degrees and lists open questions.

\subsection{AI disclosure}

The construction and the proofs were found with GPT-6.3 Astra. The comparison with the literature, the
text and some changes to the statements and proofs were produced with Claude Opus~5.5. Claude Fable~5.2 was used to review the manuscript and its
citations, and it suggested \cref{prop:galois}. \Cref{prop:noplane} was derived with Claude Opus~5.5 from a
result of Dubouloz, Kunyavski\u{\i} and Regeta. The author directed the research and chose the problem
and the standards for publication. The author is responsible for the submission.

\section{Polynomials with prescribed critical values}\label{sec:polynomials}

The morphism $\pi$ of \cref{sec:morphism} needs a polynomial $B$ whose derivative is an $(m-1)$-st power
and whose critical values are given roots of $f$. In this section, we show that $B$ exists. Over the
complex numbers, this is a case of a theorem of Thom \cite{Thom} on polynomials with prescribed
ramification, which is stated in \cite[Lemma~2.2]{DuboulozPalka}. It is also a case of a theorem of Beardon,
Carne and Ng \cite[Theorem~6.2]{BCN}, whose proof uses Riemann surfaces. We give an algebraic proof. It uses a system of
homogeneous equations, and the argument that this system has only the trivial solution is that of
\cite[Lemma~2.1]{BCN}.

\begin{lemma}\label{lem:critical}
Let $r\ge2$ and $m\ge2$ be integers, let $N=1+r(m-1)$, and let $\beta_1,\dots,\beta_r\in k$ be
distinct. There are a polynomial $A\in k[z]$ with exactly $r$ roots $a_1,\dots,a_r$, all simple, and a
polynomial $B\in k[z]$ of degree $N$ such that
\[
  \frac{dB}{dz}=A^{m-1}\qquad\text{and}\qquad B(a_j)=\beta_j\quad(1\le j\le r).
\]
The polynomial $B-\beta_j$ has the root $a_j$ with multiplicity $m$ and $N-m\ge1$ simple roots. For
every other $\beta\in k$, the polynomial $B-\beta$ has $N$ simple roots.
\end{lemma}

\begin{proof}
We fix the root $a_1=0$ and the value $B(0)=\beta_1$, and we solve the remaining $r-1$ equations
$B(a_j)=\beta_j$ for the other roots of $A$. For $a=(a_1,\dots,a_r)\in k^r$ with $a_1=0$, let
$A_a(z)=\prod_{j=1}^r(z-a_j)$, and let $B_a$ be the polynomial of degree $N$ with
\[
  \frac{dB_a}{dz}=A_a^{m-1}\qquad\text{and}\qquad B_a(0)=\beta_1.
\]
It exists and is unique because $k$ has characteristic zero, and its coefficients are polynomials in
$a_2,\dots,a_r$. For $2\le j\le r$, put $h_j(a)=B_a(a_j)-\beta_1$. Let $\lambda\in k$. Since
$A_{\lambda a}(\lambda z)=\lambda^rA_a(z)$, the polynomials $B_{\lambda a}(\lambda z)-\beta_1$ and
$\lambda^N(B_a(z)-\beta_1)$ have the same derivative, and both vanish at $0$, so they are equal. Hence
$h_j(\lambda a)=\lambda^Nh_j(a)$, and $h_j$ is a homogeneous polynomial of degree $N$ in $a_2,\dots,a_r$.

We show that $h_2,\dots,h_r$ have only the trivial common zero. Let $a$ be a common zero, and let
$s$ be the number of distinct elements among $a_1,\dots,a_r$. At each of them, $B_a-\beta_1$
vanishes, with a multiplicity one larger than that of $dB_a/dz=A_a^{m-1}$. The sum of these
multiplicities is $s+r(m-1)=s+N-1$. It is at most $\deg B_a=N$, so $s=1$, and $a=0$ because $a_1=0$.

In the projective space $\PP^{r-1}$ with coordinates $t,a_2,\dots,a_r$, the $r-1$ hypersurfaces
$h_j(a)=(\beta_j-\beta_1)t^N$ have a common point. It does not lie on $t=0$. Otherwise, $a$ would
be a non-trivial common zero of $h_2,\dots,h_r$. Hence we can take $t=1$. For this $a$, put $A=A_a$
and $B=B_a$. Then $B(a_j)=\beta_j$ for all $j$, and the $a_j$ are distinct because the $\beta_j$ are.

A multiple root of $B-\beta$ is a root of $dB/dz$, hence one of the $a_j$, and then $\beta=\beta_j$. The
multiplicity of $a_j$ as a root of $B-\beta_j$ is $1+(m-1)=m$. The other $N-m=(r-1)(m-1)\ge1$ roots of
$B-\beta_j$ are simple.
\end{proof}

\section{An \'etale morphism between two Danielewski surfaces}\label{sec:morphism}

In this section, we construct the morphism $\pi\colon D_g\to D_f$ and describe it over the curve $x=0$,
where the omitted points of \cref{thm:main}~\ref{main:finite} will lie.

Let $b_1,\dots,b_d$ be the roots of $f$. We apply \cref{lem:critical} with roots of $f$ as critical
values. The roots $b_2,\dots,b_d$ have to be critical values, because the critical points provide the
additional preimages in \cref{lem:lines}~\ref{lines:second}. Hence the number $r$ of critical points is at
least $d-1$. We also need $r\ge2$, because $B-b_2$ has no simple root if $r=1$, and we use a simple root of
each $B-b_i$ as a root of $g$. For $d=2$, we therefore take $b_1$ as a second critical value.
\Cref{lem:data} lists the properties of the polynomials in the formula for $\pi$ that we need.

\begin{lemma}\label{lem:data}
Let $m\ge2$, let $f\in k[z]$ be a polynomial of degree $d\ge2$ with simple roots $b_1,\dots,b_d$, and
let $r$ and $N$ be as in \eqref{eq:N}. There are polynomials $A,B,C,g\in k[z]$ with the following
properties.
\begin{enumerate}
\item\label{data:B} The polynomial $A$ has exactly $r$ roots $a_1,\dots,a_r$, all simple, and $B$ has degree
$N$ with $dB/dz=A^{m-1}$. Every value $B(a_j)$ is a root of $f$, and each of the roots
$b_2,\dots,b_d$ equals $B(a_j)$ for some $j$.
\item\label{data:simple} For every $\beta\in k$, the polynomial $B-\beta$ has a simple root.
\item\label{data:g} The polynomial $g$ is $\prod_{i=1}^d(z-c_i)$ with distinct $c_1,\dots,c_d\in k$ such that
$B(c_i)=b_i$ and $A(c_i)\ne0$ for all $i$.
\item\label{data:C} The polynomial $C$ satisfies
\begin{equation}\label{eq:C}
  f(B(z))=A(z)^m\,g(z)\,C(z),\qquad C(a_j)\ne0,\quad C(c_i)\ne0\quad\text{for all $i$ and $j$}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{lem:critical} to the $r$ values $b_1,b_2$ if $d=2$, and to the $r$ values $b_2,\dots,b_d$ if
$d\ge3$. This gives $A$ and $B$ with the properties \ref{data:B} and \ref{data:simple}. For $1\le i\le d$,
let $c_i$ be a simple root of $B-b_i$. The $c_i$ are distinct because $B(c_i)=b_i$, and $A(c_i)\ne0$ because
$c_i$ is not a root of $dB/dz$. This proves \ref{data:g}. Since the roots of $f$ are simple, the polynomial
$f\circ B$ vanishes at every $a_j$ with multiplicity exactly $m$ and at every $c_i$ with multiplicity
exactly $1$. Hence it is divisible by $A^mg$, and the quotient $C$ has no zero at any $a_j$ or $c_i$.
\end{proof}

The polynomial $g$ has degree $d$ and simple roots, so $D_g$ is again a Danielewski surface. The
equation \eqref{eq:C} will show that $\pi$ maps $D_g$ to $D_f$. To show that $\pi$ is \'etale, we compare
two-forms. The surface $D_f$ carries the form
\begin{equation}\label{eq:form}
  \omega_f=\frac{dx\wedge dz}{x^m}=\Bigl(\frac{df}{dz}\Bigr)^{-1}dx\wedge dy.
\end{equation}

\begin{lemma}\label{lem:form}
Let $f\in k[z]$ be a polynomial of degree $d\ge2$ with simple roots. The surface $D_f$ is smooth and
irreducible, and $\omega_f$ is a regular two-form on $D_f$ without zeros.
\end{lemma}

\begin{proof}
The polynomial $x^my-f(z)$ has degree one in $y$, and its coefficients $x^m$ and $f(z)$ are coprime,
so it is irreducible. On $D_f$, the relation
$mx^{m-1}y\,dx+x^m\,dy=(df/dz)\,dz$ holds, and it gives the equality in \eqref{eq:form}. If $x=0$ at a point
of $D_f$, then $f(z)=0$ there, and $df/dz\ne0$ because the roots of $f$ are simple. Thus $D_f$ is
covered by the open subsets $x\ne0$ and $df/dz\ne0$. The equation $x^my=f(z)$ shows that $D_f$ is smooth
on both, with local coordinates $x,z$ on the first and $x,y$ on the second. By \eqref{eq:form},
$\omega_f$ is regular and has no zeros on either of them.
\end{proof}

\begin{proposition}\label{prop:pi}
Let $f$, $g$, $A$, $B$, $C$ and $N$ be as in \cref{lem:data}. The formula
\[
  \pi(x,y,z)=\bigl(x\,A(z),\ y\,C(z),\ B(z)\bigr)
\]
defines an \'etale morphism $\pi\colon D_g\to D_f$ of geometric degree $N$.
\end{proposition}

\begin{proof}
On $D_g$, one has $(xA(z))^m\,yC(z)=A(z)^mg(z)C(z)=f(B(z))$, so $\pi$ maps $D_g$ to $D_f$. Where
$xA(z)\ne0$,
\[
  \pi^*\omega_f=\frac{A(z)\,dx\wedge dB(z)}{x^mA(z)^m}=\frac{1}{A(z)^{m-1}}\,\frac{dB}{dz}\,\omega_g=\omega_g.
\]
Both sides are regular on the irreducible surface $D_g$, so they agree everywhere. By
\cref{lem:form}, $\omega_f$ and $\omega_g$ have no zeros. Hence the differential of $\pi$ is an
isomorphism at every point, and $\pi$ is \'etale. The function field of $D_g$ is $k(x,z)$, and $\pi$
identifies that of $D_f$ with the subfield $k(xA(z),B(z))$. Since $k(x,z)=k(xA(z),z)$, the geometric degree of
$\pi$ is $[k(z):k(B(z))]=N$.
\end{proof}

The curve $x=0$ is the disjoint union of $d$ lines on each of the two surfaces. \Cref{tab:notation} fixes
the notation for these lines and for one point on each of them, and \cref{fig:graph} shows how they are
related to the polynomial $B$.

\begin{table}[H]
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & On $D_f$ & On $D_g$\\\midrule
roots & $b_1,\dots,b_d$ of $f$ & $c_1,\dots,c_d$ of $g$, with $B(c_i)=b_i$\\
lines in $x=0$ & $L_i=\{x=0,\ z=b_i\}$ & $M_i=\{x=0,\ z=c_i\}$\\
points on them & $p_i=(0,0,b_i)$ & $q_i=(0,0,c_i)$\\
\bottomrule
\end{tabular}
\caption{The lines over $x=0$ and their points, for $1\le i\le d$.}
\label{tab:notation}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=0.95cm,font=\footnotesize,
  omit/.style={circle,draw,fill=white,inner sep=1.5pt},pt/.style={circle,fill,inner sep=1.4pt}]
\foreach \h/\i in {1/2,0.36/1,-1/3} {
  \draw[black!45] (-2.6,\h)--(2.6,\h);
  \node[left] at (-2.6,\h) {$b_\i$};
  \draw[thick] (4.1,\h)--(6.9,\h);
  \node[right] at (6.9,\h) {$L_\i$};}
\draw[thick] plot[domain=-2.2:2.2,samples=80] (\x,{(\x*\x*\x-3*\x)/2});
\node[right] at (2.2,2) {$B$};
\draw (-2.6,-2.3)--(2.6,-2.3);
\foreach \x/\h/\l/\s in {-2/-1/c_3/omit,-1/1/a_1/pt,-0.245/0.36/c_1/pt,1/-1/a_2/pt,2/1/c_2/omit} {
  \draw[densely dotted] (\x,\h)--(\x,-2.3);
  \node[\s] at (\x,\h) {};
  \node[below] at (\x,-2.3) {$\l\mathstrut$};}
\node[omit,label={[label distance=-1pt]above:$p_2$}] at (5.5,1) {};
\node[omit,label={[label distance=-1pt]above:$p_3$}] at (5.5,-1) {};
\end{tikzpicture}
\caption{Left: the graph of $B$ for $d=3$ and $m=2$, with the critical points $a_1$, $a_2$ and the roots
$c_1$, $c_2$, $c_3$ of $g$. Right: the lines $L_i$ in $D_f$. The white points of the graph lie
over $c_2$ and $c_3$. In \cref{sec:proof}, we remove the corresponding lines $M_2$ and $M_3$ from $D_g$, and
the image of the remaining plane omits the white points $p_2$ and $p_3$.}
\label{fig:graph}
\end{figure}

\Cref{lem:lines} shows that $p_i$ has only one preimage under $\pi$, while for $i\ge2$ every other point of
$L_i$ has preimages with $x\ne0$ as well. The first fact gives the omitted points in
\cref{thm:main}~\ref{main:finite}, and the second makes the surjection in
\cref{thm:main}~\ref{main:onto} possible.

\begin{lemma}\label{lem:lines}
The morphism $\pi\colon D_g\to D_f$ of \cref{prop:pi} has the following properties, with the notation of
\cref{tab:notation}.
\begin{enumerate}
\item\label{lines:generic} Every point of $D_f$ with $x\ne0$ is the image of a point with $x\ne0$.
\item\label{lines:iso} For $1\le i\le d$, the morphism $\pi$ maps $M_i$ isomorphically onto $L_i$, and
$q_i$ to $p_i$.
\item\label{lines:second} For $2\le i\le d$, every point of $L_i$ other than $p_i$ is the image of a
point with $x\ne0$.
\item\label{lines:fiber} For $1\le i\le d$, the only preimage of $p_i$ is $q_i$.
\end{enumerate}
In particular, $\pi$ is surjective.
\end{lemma}

\begin{proof}
\ref{lines:generic} Let $(x_0,y_0,z_0)\in D_f$ with $x_0\ne0$. By \cref{lem:data}~\ref{data:simple}, $B-z_0$ has a
simple root $\zeta$, so $A(\zeta)\ne0$. The point of $D_g$ with $x=x_0/A(\zeta)$ and $z=\zeta$ is
mapped to a point with the coordinates $x_0$ and $z_0$, which is the given one because $x_0\ne0$.

\ref{lines:iso} On $M_i$, the morphism is $(0,y,c_i)\mapsto(0,C(c_i)y,b_i)$, and $C(c_i)\ne0$.

\ref{lines:second} Let $(0,y_0,b_i)$ be a point of $L_i$ with $y_0\ne0$ and $i\ge2$. Since $b_i$ is a
critical value of $B$, there is $j$ with $B(a_j)=b_i$. Put $z=a_j$ and $y=y_0/C(a_j)$, and choose
$x\in k$ with $x^m=g(a_j)/y$. Since $A$ does not vanish at the roots of $g$, we have
$g(a_j)\ne0$, and hence $x\ne0$. The point $(x,y,z)$ lies on $D_g$ and is mapped to $(0,y_0,b_i)$.

\ref{lines:fiber} Let $\pi(x,y,z)=p_i$. If $x\ne0$, then $A(z)=0$, so $z$ is some $a_j$, and
$x^my=g(a_j)\ne0$ gives $y\ne0$. Then $yC(a_j)\ne0$, which contradicts $\pi(x,y,z)=p_i$. Hence $x=0$,
and \ref{lines:iso} shows that the point is $q_i$.

The surjectivity of $\pi$ follows from \ref{lines:generic} and \ref{lines:iso}.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:main}}{the main theorem}}\label{sec:proof}

For part \ref{main:finite} of \cref{thm:main}, we restrict $\pi$ to an open affine plane in $D_g$.

\begin{lemma}\label{lem:chart}
Let $g(z)=\prod_{i=1}^d(z-c_i)$ with distinct $c_1,\dots,c_d\in k$, and let $M_i$ be the line $x=0$,
$z=c_i$ in $D_g$. With $w=u^mv$, the morphism
\[
  \iota\colon\A^2\to D_g,\qquad
  \iota(u,v)=\Bigl(u,\ v\prod_{i=2}^d(c_1+w-c_i),\ c_1+w\Bigr),
\]
is an isomorphism onto the open subset $D_g\setminus(M_2\cup\dots\cup M_d)$.
\end{lemma}

\begin{proof}
The point $\iota(u,v)$ satisfies $x^my=w\prod_{i\ge2}(c_1+w-c_i)=g(c_1+w)=g(z)$. If $u=0$, then $z=c_1$,
so the image does not meet $M_2,\dots,M_d$. On $D_g\setminus(M_2\cup\dots\cup M_d)$, the function
\[
  \frac{z-c_1}{x^m}=\frac{y}{\prod_{i\ge2}(z-c_i)}
\]
is regular. Indeed, the left side is defined where $x\ne0$. The points with $x=0$ lie on $M_1$, and the
right side is defined near them because $z=c_1$ there. The coordinate $x$ and this function are the
components of the inverse of $\iota$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
\ref{main:finite} Let $\pi\colon D_g\to D_f$ be the morphism of \cref{prop:pi}, and let
$\varphi=\pi\circ\iota$. It is \'etale of geometric degree $N$ by \cref{prop:pi} and \cref{lem:chart}. The image of
$\iota$ contains $M_1$ and all points of $D_g$ with $x\ne0$. By
\cref{lem:lines}~\ref{lines:generic}--\ref{lines:second}, the image of $\varphi$ contains all points of
$D_f$ except possibly $p_2,\dots,p_d$. By \cref{lem:lines}~\ref{lines:fiber}, the only preimage of $p_i$
under $\pi$ is $q_i$, which lies on $M_i$ and hence not in the image of $\iota$ for $i\ge2$. Thus
$\varphi$ omits exactly the $d-1$ points $p_2,\dots,p_d$.

\ref{main:onto} First let $n=2$. The proof of \ref{main:finite}, applied to $g$ with its roots in the
order $c_1,\dots,c_d$, gives an \'etale morphism $\psi\colon\A^2\to D_g$ of geometric degree $N$ that omits exactly
$q_2,\dots,q_d$. The composition $\pi\circ\psi$ is not surjective, because $q_i$ is the only preimage of
$p_i$. We therefore first move the points $q_i$ along the lines $M_i$. The formula
\[
  \tau(x,y,z)=\Bigl(x,\ y+\frac{g(z+x^m)-g(z)}{x^m},\ z+x^m\Bigr)
\]
defines a morphism $\tau\colon D_g\to D_g$, because the fraction is a polynomial in $x$ and $z$ and the
image satisfies the equation of $D_g$. It is an automorphism with the inverse
\[
  (x,y,z)\mapsto\Bigl(x,\ y+\frac{g(z-x^m)-g(z)}{x^m},\ z-x^m\Bigr).
\]
For $g(z)=z^d-1$, this automorphism is a special case of \cite[(2.4)]{DuboulozPalka}.
At $x=0$, the fraction in the formula for $\tau$ takes the value $dg/dz$, so
\[
  \tau(q_i)=\Bigl(0,\ \frac{dg}{dz}(c_i),\ c_i\Bigr)\in M_i,\qquad \frac{dg}{dz}(c_i)\ne0 .
\]

We show that $\pi\circ\tau\circ\psi$ is surjective. The morphism $\pi$ is surjective, and
$\tau\circ\psi$ omits exactly the points $\tau(q_2),\dots,\tau(q_d)$. Hence only the points
$\pi(\tau(q_i))$ with $2\le i\le d$ could be omitted. By \cref{lem:lines}~\ref{lines:iso},
$\pi(\tau(q_i))$ is a point of $L_i$ other than $p_i$. By \cref{lem:lines}~\ref{lines:second}, it is also
the image of a point of $D_g$ with $x\ne0$, and this point is in the image of $\tau\circ\psi$. Thus
$\pi\circ\tau\circ\psi$ is surjective. It is \'etale of geometric degree $N^2$, because $\pi$ and $\psi$ are
\'etale of geometric degree $N$.

Now let $n\ge3$, and suppose that \ref{main:onto} holds for $n-1$ and for all polynomials of degree $d$
with simple roots. Since $N$ depends only on $m$ and $d$, there is a surjective \'etale morphism
$\A^2\to D_g$ of geometric degree $N^{n-1}$. Its composition with the surjective morphism $\pi$ has geometric degree $N^n$.
\end{proof}

For $m=d=2$, the morphism $\pi$ is the morphism $\eta$ of \cref{ex:cubic} in other coordinates. We use
this to prove that $\eta$ is surjective and \'etale and to determine the image of $\eta\circ\iota$.

\begin{example}\label{ex:two}
Let $m=2$ and $f(z)=z^2-1$, with the roots $b_1=1$ and $b_2=-1$. The polynomials
\[
  A(z)=\tfrac32(1-z^2),\qquad B(z)=\tfrac12(3z-z^3),\qquad C(z)=\tfrac19,\qquad g(z)=z^2-4
\]
have the properties of \cref{lem:data} with $c_1=-2$ and $c_2=2$. Indeed, $dB/dz=A$, and
\[
  B(z)-1=-\tfrac12(z-1)^2(z+2),\qquad B(z)+1=-\tfrac12(z+1)^2(z-2).
\]
The product of these two polynomials is $f(B(z))=A(z)^2g(z)C(z)$. For $\beta\ne\pm1$, all roots of $B-\beta$ are
simple, because $\pm1$ are the only critical values of $B$.

The isomorphism $(x,y,z)\mapsto(-\frac23x,9y,-2z)$ from the surface $D$ of \cref{ex:cubic} to $D_g$ turns
$\pi$ into $\eta$ and maps the line $x=0$, $z=-1$ to $M_2$. The complement of this line in $D$ is the
image of the morphism $\iota$ of \cref{ex:cubic}, by \cref{lem:chart} for the polynomial $z^2-1$. Hence
$\eta$ is surjective and \'etale of geometric degree $3$ by \cref{prop:pi,lem:lines}, and the proof of \cref{thm:main}~\ref{main:finite} shows that
$\eta\circ\iota$ omits only the point $p_2=(0,0,-1)$.
\end{example}

\begin{remark}\label{rem:dp}
Let $k=\C$ and $f(z)=z^d-1$. We show that a theorem of Dubouloz and Palka gives an \'etale morphism
$\A^2\to D_f$ of geometric degree $1+d(m-1)$ whose image omits exactly $d-1$ points. By
\cite[Theorem~D]{DuboulozPalka}, applied with $(k,r,\alpha)=(d,m,1)$ in the notation of that theorem, $D_f$ has an
\'etale endomorphism of this geometric degree. By \cite[(4.6)]{DuboulozPalka}, it is given by the formula in
\cref{prop:pi} with $g=f$ and certain polynomials $A$, $B$ and $C$. They have the following properties by
\cite[(4.3)--(4.5)]{DuboulozPalka}.
\begin{enumerate}
\item One has $B(b)=b$ and $A(b)\ne0$ for every root $b$ of $f$.
\item\label{dp:critical} The polynomial $A$ has $d$ simple roots, and $B$ maps them bijectively onto the roots of $f$.
\item The equation \eqref{eq:C} holds with $g=f$.
\end{enumerate}
Since the endomorphism is \'etale, $dB/dz$ is a constant multiple of $A^{m-1}$. By \ref{dp:critical}, at most
one root of $B-\beta$ is a root of $A$, with multiplicity $m$, so $B-\beta$ has a simple root for every
$\beta\in k$. The proofs of \cref{lem:lines} and \cref{thm:main}~\ref{main:finite} use no
other properties, so they apply to this endomorphism with $c_i=b_i$.
\end{remark}

\section{Equivariant morphisms}\label{sec:equivariant}

To prove \cref{thm:equivariant}, we write an equivariant morphism in terms of three polynomials in one
variable and compare the multiplicities of their roots.

\begin{proof}[Proof of \cref{thm:equivariant}]
Let $w=u^mv$, and let $\varphi\colon\A^2\to D_f$ be an equivariant \'etale morphism. For the action on
$\A^2$ in \eqref{eq:actions}, the monomial $u^iv^j$ has weight $i-mj$. The three
coordinates of $\varphi$ have the weights $1$, $-m$ and $0$, so there are polynomials $P,Q,R\in k[w]$ with
\[
  \varphi(u,v)=\bigl(u\,P(w),\ v\,R(w),\ Q(w)\bigr).
\]
Since $\varphi$ maps into $D_f$,
\begin{equation}\label{eq:eq-surface}
  f(Q(w))=w\,P(w)^m\,R(w).
\end{equation}
An \'etale morphism is dominant, so $P\ne0$ and $Q$ is not constant. From
$du\wedge dw=u^m\,du\wedge dv$, we obtain
\[
  \varphi^*\omega_f=\frac{P(w)\,du\wedge dQ(w)}{u^mP(w)^m}=\frac{1}{P(w)^{m-1}}\,\frac{dQ}{dw}\,du\wedge dv .
\]
This form has no zeros because $\varphi$ is \'etale. Hence the coefficient of $du\wedge dv$ is a unit of $k[u,v]$,
that is, a constant $\lambda_0\ne0$, and
\begin{equation}\label{eq:eq-derivative}
  \frac{dQ}{dw}=\lambda_0P^{m-1}.
\end{equation}
The function field $k(u,w)$ of $\A^2$ equals $k(uP(w),w)$, so the geometric degree of $\varphi$ is $[k(w):k(Q(w))]=\deg Q$.

\emph{The roots of $P$.} Let $\alpha$ be a root of $P$ of multiplicity $e$. By \eqref{eq:eq-surface},
$Q(\alpha)$ is a root of $f$, and all roots of $f$ are simple. By \eqref{eq:eq-derivative}, the left side of
\eqref{eq:eq-surface} therefore vanishes at $\alpha$ with multiplicity $1+e(m-1)$. The right side
vanishes there with multiplicity at least $me$, and more if $\alpha=0$ or $R(\alpha)=0$. From
$me\le1+e(m-1)$, we obtain $e\le1$. Thus equality holds, and
\begin{equation}\label{eq:eq-roots}
  e=1,\qquad\alpha\ne0,\qquad R(\alpha)\ne0\qquad\text{for every root $\alpha$ of $P$}.
\end{equation}

\emph{The omitted points.} By \eqref{eq:eq-surface}, $Q(0)$ is a root of $f$, and we number the roots so
that $Q(0)=b_1$. Let $L_i$ and $p_i$ be as in \cref{tab:notation}. Consider a point $(u,v)$ that $\varphi$
maps into the curve $x=0$. If $u=0$, then $w=0$, and the image lies on $L_1$. If $u\ne0$, then $P(w)=0$.
By \eqref{eq:eq-roots}, $w\ne0$ and $R(w)\ne0$, so $v\ne0$ and the image has $y=vR(w)\ne0$. In both cases,
the image is none of $p_2,\dots,p_d$. Hence $\varphi$ omits these $d-1$ points.

\emph{The geometric degree.} Suppose that $\varphi$ omits only finitely many points. We show that
$\deg P\ge r$. For $2\le i\le d$, the image of $\varphi$ meets the line $L_i$, because $L_i$ is infinite. A point
$(u,v)$ that is mapped into $L_i$ has $u\ne0$ and $P(w)=0$, as we have just seen, so $P$ has a root $\alpha$
with $Q(\alpha)=b_i$. Hence $\deg P\ge d-1$. It remains to exclude the case $d=2$ and $\deg P=1$. Let
$\alpha$ be the only root of $P$ in this case. Then $Q(\alpha)=b_2$. By \eqref{eq:eq-derivative}, $Q$ has
degree $m$, and $\alpha$ is a root of $Q-b_2$ of multiplicity $m$, so it is the only root. For $x_0\ne0$, a
preimage of the point $(x_0,0,b_2)$ of $D_f$ would have $w=\alpha$ and hence $uP(w)=0\ne x_0$. Thus
$\varphi$ omits infinitely many points, a contradiction. Hence $\deg P\ge\max(2,d-1)=r$, and
\eqref{eq:eq-derivative} gives $\deg Q=1+(m-1)\deg P\ge N$. Since $\deg Q$ is the geometric degree of $\varphi$, this is the
claimed bound.

\emph{An equivariant morphism that attains the bounds.} The morphism $\pi\circ\iota$ in the proof
of \cref{thm:main}~\ref{main:finite} has geometric degree $N$ and omits exactly $d-1$ points. The functions $u^mv$ on
$\A^2$ and $z$ on $D_g$ are invariant under the actions \eqref{eq:actions}, so the formulas for $\iota$ and
$\pi$ show that both morphisms are equivariant.
\end{proof}

\begin{remark}\label{rem:charp}
\Cref{thm:main,thm:equivariant} also hold over an algebraically closed field of characteristic $p>N$. In the
proof of \cref{lem:critical}, the integers from $1$ to $N$ are then invertible, so $B_a$ exists and is
unique. All multiplicities in that proof are at most $N$, hence not divisible by $p$, and they are related
to the multiplicities of the derivative as in characteristic zero. The rest of the proof of \cref{thm:main}
does not use the characteristic.

In the proof of \cref{thm:equivariant}, two steps change. First, let $\nu$ be the multiplicity with which
the left side of \eqref{eq:eq-surface} vanishes at a root $\alpha$ of $P$ of multiplicity $e$. It is also
the multiplicity of $\alpha$ as a root of $Q-Q(\alpha)$. By \eqref{eq:eq-derivative}, one has
$\nu=1+e(m-1)$ if $p\nmid\nu$, and $\nu\le e(m-1)$ if $p\mid\nu$. Since $me\le\nu$, the second case is
impossible, and \eqref{eq:eq-roots} follows as before. Second, if $p\nmid\deg Q$, then
\eqref{eq:eq-derivative} gives $\deg Q=1+(m-1)\deg P$, and the proof applies as before. If $p\mid\deg Q$, then
$\deg Q\ge p>N$, and the bound holds as well.
\end{remark}

\section{Least geometric degrees and open questions}\label{sec:questions}

Our construction needs $m\ge2$, because the polynomial $B$ must have critical points. This leaves the case
$m=1$ of the question of Borisov, Gabber and Vasiu \cite[Remark~25.5]{BGV}.

\begin{question}\label{q:quadric}
Is there an \'etale morphism from $\A^2$ to the surface $xy=z(z-1)$ whose image has a finite
complement?
\end{question}

Geometrically, this surface is the complement of the diagonal in $\PP^1\times\PP^1$ \cite[\S2]{BGV}. The
question concerns characteristic zero, because Borisov, Gabber and Vasiu construct a surjective \'etale
morphism from $\A^2$ to this surface in positive characteristic \cite[\S25]{BGV}.

\begin{proposition}\label{prop:noplane}
For $m=1$, there is no \'etale morphism $D_f\to\A^2$.
\end{proposition}

\begin{proof}
The form $\omega_f=dx\wedge dz/x$ is regular and has no zeros on $D_f$, by the proof of \cref{lem:form}. Every
unit of the coordinate ring of $D_f$ is constant, and the class of $\omega_f$ in algebraic de Rham cohomology is
non-zero \cite[Proposition~6\,(1) and~(4)]{DKR}. Let $s,t$ be the coordinates of $\A^2$. If
$\psi\colon D_f\to\A^2$ were \'etale, the form $\psi^*(ds\wedge dt)$ would have no zeros, hence it would equal
$\lambda\omega_f$ for some $\lambda\in k^*$. But it is exact, being $d\bigl(\psi^*(s\,dt)\bigr)$, a contradiction.
\end{proof}

\begin{remark}\label{rem:peretz}
For $d=2$ and $k=\C$, \cref{prop:noplane} is due to Peretz \cite[p.~296 and Theorem~4]{Peretz}. Indeed, we
may then take $f=z(z+1)$. With $c_1=0$ and $(u,v)=(V,U)$, the chart of \cref{lem:chart} for $m=1$ identifies
the coordinate ring of $D_f$ with the ring $\C[V,VU,VU^2+U]$ of \cite[Theorem~4]{Peretz}, with $N=2$ and
$\alpha=1$ in the notation of that theorem.
\end{remark}

By \cref{prop:noplane}, the surfaces $D_f$ with $m=1$ cannot occur as the surface $X$ in the
factorizations $\A^2\to X\to\A^2$ of the introduction. For $m\ge2$, we do not know whether there are \'etale
morphisms $D_f\to\A^2$. The proof of \cref{prop:noplane} does not extend to this case, because then
$\omega_f=d\bigl(x^{1-m}dz/(1-m)\bigr)$ is exact. Here $x^{1-m}dz$ is regular on $D_f$: it equals
$(df/dz)^{-1}(my\,dx+x\,dy)$ where $df/dz\ne0$, by the relation in the proof of \cref{lem:form}, and $x\ne0$
elsewhere.
For $m=2$ and $f=z(z-1)$, the question is also asked in \cite[Question~8.1]{AdachiFibrations}, where this
surface appears as $x(x-1)+y^2z=0$.

The remaining questions concern the geometric degrees in \cref{thm:main}, with $m$, $f$ and $N$ as in that
theorem. \Cref{thm:equivariant} gives the lower bound $N$ only for equivariant morphisms. Without
equivariance, an argument of Miyanishi gives the following bound.

\begin{proposition}\label{prop:galois}
Let $\varphi\colon\A^2\to D_f$ be an \'etale morphism whose image has a finite complement. The corresponding
extension of function fields is not Galois. In particular, the geometric degree of $\varphi$ is at least $3$.
\end{proposition}

\begin{proof}
The morphism $\varphi$ and the polynomial $f$ are defined over an algebraically closed subfield of $k$ that has
finite transcendence degree over $\Q$ and hence embeds into $\C$. An extension of algebraically closed base
fields does not change whether $\varphi$ is \'etale, whether its image has a finite complement, and whether
the extension of function fields is Galois. Hence we may assume that $k=\C$.

We first show that $D_f$ is
simply connected. It is smooth and irreducible by \cref{lem:form}. After a scaling of $y$, the polynomial $f$ is
monic, and \cref{lem:chart} gives a non-empty open subset of $D_f$ that is isomorphic to $\A^2$. The
fundamental group of this subset is trivial and surjects onto that of $D_f$, as in
\cite[Definition~1.5\,(2)]{Miyanishi2005}.

Suppose now that the extension is Galois. A Galois affine pseudo-covering of a simply connected smooth
affine variety is an isomorphism \cite[\S3]{Miyanishi2005}, so $\varphi$ is an isomorphism. But $D_f$ is the
disjoint union of $d$ lines and the open subset $x\ne0$, which is isomorphic to $(\A^1\setminus\{0\})\times\A^1$.
Hence its Euler characteristic is $d\ge2$. The Euler characteristic of $\A^2$ is $1$, a contradiction. This
proves that the extension is not Galois. The geometric degree is at least $3$, because extensions of
degree $1$ and $2$ are Galois.
\end{proof}

One has $N=3$ exactly for $m=2$ and $d\le3$. In these cases, the morphism of
\cref{thm:main}~\ref{main:finite} has the least geometric degree among all \'etale morphisms $\A^2\to D_f$
whose image has a finite complement.

\begin{question}\label{q:finite}
Let $N\ge4$. Is $N$ the least geometric degree of an \'etale morphism $\A^2\to D_f$ whose image has a finite
complement?
\end{question}

By \cref{prop:galois}, a surjective \'etale morphism $\A^2\to D_f$ has geometric degree at least $3$. The
surjective morphisms of \cref{thm:main}~\ref{main:onto} have geometric degree at least $N^2$.

\begin{question}\label{q:onto}
What is the least geometric degree of a surjective \'etale morphism $\A^2\to D_f$? Is it smaller than $N^2$?
\end{question}

\end{document}